\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,graphicx,xcolor}
\usepackage{lmodern,placeins}
\author{}
\newcommand{\scope}[1]{\par\smallskip\noindent\textit{Scope.} #1\par}
\definecolor{ink}{HTML}{154D61}
\usepackage[colorlinks,allcolors=ink,pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={Arbitrarily many positive equilibria with at most two nondegenerate equilibria in conservative bimolecular mass-action systems}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathcal F}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\newcommand{\dd}{\mathrm d}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{black} Arbitrarily many positive equilibria with at most\\[3pt]
two nondegenerate equilibria in conservative\\[3pt]
bimolecular mass-action systems\par}
\end{center}
\begin{abstract}
Joshi and Shiu's nondegeneracy conjecture asks whether the maximum number of positive equilibria in a stoichiometric class, when finite, can always be attained with all of them nondegenerate. We give a counterexample. For each integer $k\ge3$ we construct a conservative network in which, at every positive total concentration, the maximum number of positive equilibria is $k$ and the maximum number of nondegenerate positive equilibria is two. Different rates attain the two maxima. Each complex consists of two distinct species. The proof reduces the count to a planar map with $k$ singular preimages at one target and at most two preimages elsewhere. For any network of finite positive capacity, a count above the nondegenerate maximum requires an equilibrium of corank at least two. Such parameters have codimension at least two in the joint space of rates and conservation totals. Both bounds are sharp. Lean verifies the constructions, the cubic size bound at full rank, the two obstructions and the Gaussian scan limit. We prove the conservative size bound separately.
\end{abstract}
\section{The two capacities}

Suppose a network has three positive equilibria, all singular. Can we change the rates and conservation totals so that three nondegenerate equilibria coexist? The difficulty is finding one choice of parameters that works for all three. A change that produces a regular pair near one equilibrium may leave no equilibria near the other two.

Let $Y,Z\in\mathbb Z_{\ge0}^{n\times m}$ record source and product complexes by columns. In a reaction network the ordered pairs of columns are distinct and each reaction changes its complex. The upper bounds below also apply if we drop these two requirements. Set $N=Z-Y$. The stoichiometric subspace is $S=\im N$, of dimension $r$. Independent rate constants $\kappa\in\R_{>0}^m$ give the field
\[
 f_\kappa(z)=Nq,\qquad q_j=\kappa_j\prod_i z_i^{Y_{ij}}.
\]
Choose a full-row-rank conservation matrix $W$ with rational entries and $\ker W=S$. The positive part of a stoichiometric compatibility class consists of the $z>0$ satisfying $Wz=b$ for fixed totals $b$. For given $(\kappa,b)$ we call the set of equilibria in this class the \emph{fibre}. We count distinct points, regardless of multiplicity.

An equilibrium $z$ satisfies $f_\kappa(z)=0$. It is \emph{nondegenerate}, or \emph{regular}, when the restricted Jacobian $\dd f_\kappa(z)|_S:S\to S$ is invertible. Its nullity is the \emph{corank}. The \emph{positive capacity} $p$ is the supremum of the fibre count over all $(\kappa,b)$. The \emph{nondegenerate capacity} $d$ is the corresponding supremum when we count only regular points. The two maxima, when finite, may occur at different parameters.

Joshi and Shiu \cite[Definition 2.2 and Conjecture 2.3]{JS} asked whether $p<\infty$ implies $p=d$ (the nondegeneracy conjecture). Tang and Zhang proved equality at stoichiometric rank one \cite[Theorem 6.1]{TZ}. In any rank, $2\le p<\infty$ implies $d\ge2$ by the two-state result of Feliu, Henriksson and Pascual-Escudero \cite{FHP}, as explained in Corollary~\ref{threshold}. How large can $p$ be while $d$ stays at this minimum?

The first counterexample below has 20 species and 23 reactions. Its conservative counterpart has 267 species and 421 reactions. Both attain $p=3$ and $d=2$. Figure~\ref{slice} shows what happens when we vary just one rate.

\newpage
\begin{thm}\label{main}
For each integer $k\ge3$ there is a full-rank network with $n=O(k^3)$ species, $n+3$ reactions and $(p,d)=(k,2)$. There is also a network with $O(k^7)$ species and reactions in which every complex is the sum of two distinct species, the only independent conservation law is total concentration, and the same capacities hold at each positive total. In both constructions the maximum count occurs precisely on a codimension-two linear subspace of log rates. There all $k$ points have corank two.
\end{thm}

\paragraph{Idea of the proof.}
How can the counts differ? Take distinct real numbers $a_1,\ldots,a_k$ and consider the polynomial map
\[
 P(x)=\prod_{i=1}^k(x-a_i)^2,\qquad U=P(x)+y^2,\qquad V=xU.
\]
At $U=0$ we must have $y=0$ and $x=a_i$ for some $i$. All $k$ points give the same output $(0,0)$ and both differentials vanish there. As soon as $U>0$, the quotient $V/U$ tells us $x$. We are left with $y^2=U-P(x)$, which has at most two real solutions.

Our mass-action construction gives sums of logarithms of affine functions. We can dispense with the identity $V=xU$ if, at fixed $U>0$, larger feasible values of $x$ always give larger $V$. The difficulty is comparing values across gaps where no $y$ is feasible.

\scope{The declarations \texttt{full\_rank\_examples} and \texttt{conservative\_examples} prove the existence and exceptional-set assertions. The cubic bound for the first family is formalized. The bound for the second uses the binary construction in Appendix~\ref{size}.}

\medskip
\noindent\begin{tabular*}{\linewidth}{@{}cl@{\extracolsep{\fill}}l@{}}
\toprule
& Main results & Verification\\
\midrule
1 & Arbitrary gap, including at fixed total (Theorem~\ref{main}) & Lean\\
2 & Corank, dimension and thresholds (Section~\ref{limits}) & Lean and projection theorem\\
3 & Both examples and one-rate counts (Sections 4, 6, 7.1) & Lean\\
4 & Graph sizes (Appendices~\ref{size} and \ref{formal}) & Cubic in Lean, $O(k^7)$ by hand\\
5 & Directions and Gaussian limit (Section~\ref{scans}) & Lean, decimals numerical\\
\bottomrule
\end{tabular*}
\medskip

Section~\ref{limits} explains why corank one cannot produce such a gap. The ordering argument in Section~\ref{planar} then serves both the three-state example (Section~\ref{literal}) and the general construction (Section~\ref{family}). Section~\ref{conserve} imposes conservation, and Section~\ref{scans} returns to what a parameter scan can detect.

\section{Why two dimensions are necessary}\label{limits}
Different singular points can favour different perturbations. At corank one we can overcome this difficulty by counting the regular points produced by two opposite perturbations.

\begin{thm}\label{obstruction}
Suppose $p<\infty$. In any fibre, at most $d$ points have corank zero or one. The set of parameters with more than $d$ points is semialgebraic of dimension at most $D-2$, where $D=m+n-r$ counts rates and conservation coordinates together.
\end{thm}
\paragraph{Idea of the proof.}
Count the points on two nearby fibres together. Each point of corank at most one contributes at least two regular points to that sum. An excess therefore forces the parameter into the image of a rank locus of codimension at least two.
\scope{\texttt{low\_corank\_count} and \texttt{excess\_dimension} prove the count and the Hausdorff dimension bound. The description by finitely many polynomial conditions is explicit. We use the classical projection theorem for semialgebraicity. Appendix~\ref{formal} explains the analytic proof used in Lean.}
\begin{proof}
We use concentrations $z$ and fluxes $q$ as coordinates. This makes the equilibrium condition $Nq=0$ linear. The map back to rates and totals is
\[
 \mathcal I=\{(z,q)>0:Nq=0\},\qquad
 \pi(z,q)=(q/z^Y,Wz),
\]
with componentwise notation. If nonempty, $\mathcal I$ is open in $\R^n\times\ker N$, of dimension $n+(m-r)=D$. The target $\R_{>0}^m\times\R^{n-r}$ has the same dimension. For fixed rates each equilibrium determines its flux uniquely. The kernel equations
\[
 W\dot z=0,\quad \dot q=\diag(q)Y^\top\diag(1/z)\dot z,\quad N\dot q=0
\]
identify $\ker\dd\pi$ with the restricted kernel.

Fix a target $\theta_*=(\kappa_*,b_*)$. Take disjoint neighbourhoods of its finitely many points of corank at most one. At each corank-one point the analytic inverse function theorem puts $\pi$ in the form
$(u,t)\mapsto(u,g(u,t))$ centred at zero, with $\dd g(0)=0$. Indeed, use $D-1$ independent output coordinates as source coordinates and subtract the linear part of the last component. Finiteness excludes $g(0,t)\equiv0$, so
$g(0,t)=a t^j+O(t^{j+1})$, $j\ge2$, $a\ne0$.

Choose one vector $v$ outside all the corank-one derivative images, a finite union of hyperplanes. In any such chart the two targets $\theta_*\pm\epsilon v$ have coordinates $(u_\pm,w_\pm)$ with $u_\pm=O(\epsilon)$ and $w_\pm=\pm\epsilon\beta+O(\epsilon^2)$, $\beta\ne0$. As $\epsilon\downarrow0$, we have convergence in $C^1$ on bounded $s$-intervals,
\[
 \epsilon^{-1}\big[g(u_\pm,\epsilon^{1/j}s)-w_\pm\big]
 \longrightarrow as^j\mp\beta.
\]
The terms involving $u$ are $O(|u|^2+|u||t|)$ with $t$-derivative $O(|u|)$, proving the asserted control after rescaling. Each simple real root persists with nonzero derivative, hence gives a regular preimage. For odd $j$ we obtain one regular point for each sign. For even $j$ we obtain two for one sign. Each original regular point persists for both signs. Choose $\epsilon$ small enough for all the disjoint neighbourhoods at once. Across the two targets we have counted at least two regular points for every original point of corank zero or one. At least one of the two targets therefore has at least as many regular points as the original fibre had points of corank zero or one.

The set of parameters with more than $d$ equilibria is semialgebraic. Indeed, we can require $d+1$ pairwise distinct positive solutions and project onto parameter space. It lies in $\pi(\{\rank\dd\pi\le D-2\})$. Stratify this semialgebraic rank locus so that $\pi$ has constant rank on each stratum \cite[Theorem 2.10]{DIL}. By the constant rank theorem and finite fibres the restricted rank equals the stratum dimension, hence is at most $D-2$. Semialgebraic images cannot increase dimension. This proves the joint bound without any properness assumption.
\end{proof}

\begin{cor}\label{threshold}
If $d<p<\infty$, then $p\ge3$ and $d\ge2$. At full stoichiometric rank a gap also requires $m-n\ge3$.
\end{cor}
\paragraph{Idea of the proof.}
The two-state result rules out a smaller gap. In a full-rank network one flux direction accounts for rescaling, leaving at most $m-n-1$ directions for the restricted kernel.
\scope{\texttt{two\_state} and \texttt{gap\_threshold} prove these conclusions. Appendix~\ref{formal} gives an independent analytic argument for the two-state step.}
\begin{proof}
If $\mathcal I$ is nonempty its regular points are dense. Otherwise an open region of deficient rank contains an open patch of constant maximal rank there, contradicting finite fibres. Thus $p\ge1$ implies $d\ge1$, which rules out a gap at $p=1$. If $p\ge2$, choose a fibre containing two positive equilibria. Both are isolated, and all nearby fibres are finite because $p<\infty$. The existence of a regular point somewhere on $\mathcal I$ gives the nondegenerate-network hypothesis of \cite[Corollary 5.3(i), Remark 5.4]{FHP}. That result yields $d\ge2$, ruling out a gap at $p=2$ as well.

At full rank $S=\R^n$, so there is just one positive compatibility class. A nonzero log-concentration direction in $\ker Y^\top$ would preserve the flux, and a direction sent to $\one$ would scale it. Either would give infinitely many states in the unique class through any equilibrium. Thus $Y$ has rank $n$ and $\one\notin\im Y^\top$. The corank is then
\[
 \dim\big(\diag(q)\im Y^\top\cap\ker N\big)\le m-n-1,
\]
since $\dim\ker N=m-n$ and $q=\diag(q)\one\in\ker N$ lies outside the first space. A gap requires corank at least two by Theorem~\ref{obstruction}, so $m-n-1\ge2$.
\end{proof}
The $k=3$ full-rank example in Theorem~\ref{main} attains corank two and joint codimension two in Theorem~\ref{obstruction}, with $p=3$, $d=2$ and $m-n=3$ in Corollary~\ref{threshold}. The dimension conclusion concerns the joint parameter space and need not survive projection onto rates alone.

\section{Ordering a disconnected level}\label{planar}
Fix the first output $U=c>0$. We want the second output to tell us $x$, leaving only the sign of $y$ to recover. We therefore make both outputs depend on $y$ through $s=y^2$ and choose $U$ so we can solve explicitly for $s$. The derivative $G$ below will compare second outputs within a feasible interval. At the ends of intervals we will use a different comparison.

On an open interval $I$ and $|y|<1$ set $s=y^2$ and
\[
 U=B(x)-T\log(1-s),\quad V=D(x)+TK(x,s),\quad
 G=D'+TK_x-B'(1-s)K_s .
\]
Here $T>0$, the functions are smooth for $x\in I$, $0\le s<1$, and $K(x,0)=0$.

\begin{lem}\label{order}
Suppose $B\ge0$ has exactly $k$ zeros, $D=\eta B$ for a smooth strictly increasing $\eta$, and $G>0$ for $s>0$. Then $(0,0)$ has exactly $k$ preimages, each of rank zero. Every other target has at most two preimages. A pair exists and every pair is regular.
\end{lem}
\paragraph{Idea of the proof.}
Compare two feasible points by walking to the first contact with $B=c$, comparing that contact with the last one, and walking on to the second point. The middle comparison can cross any number of gaps.
\scope{The Lean library proves the fibre counts and the regularity criterion in \texttt{Planar.Data.Good}. Differentiability and strict order of the boundary ratio suffice.}
\begin{proof}
The level $U=0$ forces $B=y=0$, so $V=0$ and both differentials vanish by minimality of $B$ and $\dd s=0$. Negative levels are empty. For $c=U>0$ feasibility means $B(x)\le c$ and
\[
 s=s_c(x)=1-\exp((B(x)-c)/T),\qquad
 \Phi_c(x)=D(x)+TK(x,s_c(x)).
\]
Since $s_c'=-(1-s_c)B'/T$, we have $\Phi_c'=G>0$ wherever $B<c$.

Take feasible $l<r$. If $B=c$ nowhere on $[l,r]$, the mean value theorem gives strict order. Otherwise let $a,b$ be the first and last points of the compact contact set there. Continuity gives $B<c$ inside both outer segments $[l,a]$ and $[b,r]$. At contacts $\Phi_c=c\eta$, so
\[
 \Phi_c(l)\le c\eta(a)\le c\eta(b)\le\Phi_c(r).
\]
The derivative gives strict inequality on the left if $l<a$ and on the right if $b<r$. In the middle, $a<b$ gives $c\eta(a)<c\eta(b)$ even if parts of $[a,b]$ are infeasible. Since $l<r$, at least one comparison is strict. The argument also covers a single contact $a=b$ and isolated feasible points.

Thus $V$ determines $x$ on the level and only the sign of $y$ remains. Direct differentiation gives
$\det\dd(U,V)=-2TyG/(1-s)$.
Any $x\in I$ with $y=\pm1/2$ gives a regular pair.
\end{proof}

\subsection{From logarithms to integer reactions}
Why do two coordinates suffice for a network with many species? At full stoichiometric rank with three more reactions than species, the equilibrium fluxes lie in a three-dimensional kernel. One coordinate sets the overall scale. The remaining two describe the relative fluxes.

Write $\ell=\F(1,x,y)^\top$ for a list of $m$ affine forms including the constant 1, positive simultaneously exactly on the rectangle. Suppose a network with $n=m-3$ species satisfies
\[
 N\F=0,\quad CY^\top=0,\quad C\one=(0,0,-1)^\top,\qquad
 C=\begin{pmatrix}u\\v\\w\end{pmatrix},
\]
where $\F,C$ have rank three and $N,Y$ rank $n$. Suppose $u\log\ell=\alpha U$ and $v\log\ell=\beta V$ with nonzero scales.

\begin{lem}\label{lift}
At any positive rates the steady states correspond bijectively to the preimages of $(u\log\kappa/\alpha,v\log\kappa/\beta)$. Restricted and planar nullities agree. Every target occurs.
\end{lem}
\paragraph{Idea of the proof.}
Normalize the flux by its constant coordinate. Two logarithmic equations then determine the normalized flux, and the third recovers the missing scale. Differentiating this recovery identifies the two kernels.
\scope{The library proves the bijection and nullity identity in \texttt{LiftData.Valid}. Surjectivity follows from the row rank of $C$ and the nonzero output scales.}
\begin{proof}
By dimensions $\ker N=\im\F$ and $\ker C=\im Y^\top$. Write a positive equilibrium flux as $q=\F(\rho,c_1,c_2)^\top$. Its entry for the constant form equals $\rho$, so $\rho>0$. Setting $x=c_1/\rho$ and $y=c_2/\rho$ gives $q=\rho\ell(x,y)$ uniquely, and positivity puts $(x,y)$ in the rectangle. Taking logarithms of the mass-action fluxes gives
\[
 Y^\top\log z=\one\log\rho+\log\ell-\log\kappa.
\]
This equation is solvable precisely when $C$ kills its right side. The first two rows impose the target and the third gives $\log\rho=w(\log\ell-\log\kappa)$. The solution is unique by injectivity, and exponentiation gives the inverse construction. Independence of $u,v$ gives surjectivity in log rates.

Remove the invertible right factor $\diag(1/z)$ from the Jacobian. Matching $\diag(q)Y^\top\xi=\F\zeta$ identifies the remaining kernel with $\ker(C\diag(1/q)\F)$ in both directions by the same image identities. Change the columns of $\F$ to $[\ell,\ell_x,\ell_y]$. Since $q=\rho\ell$, the resulting matrix after scaling is
\[
 \rho C\diag(1/q)[\ell,\ell_x,\ell_y]
 = C[\one,\partial_x\log\ell,\partial_y\log\ell]
 = \begin{pmatrix}
 0&\alpha U_x&\alpha U_y\\
 0&\beta V_x&\beta V_y\\
 -1&w\partial_x\log\ell&w\partial_y\log\ell
 \end{pmatrix}.
\]
The first two rows impose exactly the planar kernel equations. For each solution the last row determines a unique variation of the flux scale. Thus eliminating the scale preserves nullity.
\end{proof}

\section{A 20-species counterexample}\label{literal}
We first work out the case $k=3$ with singular points at $x=-1,0,1$ and $y=0$. The seven indices below specify the logarithms in both outputs. Take $I=(-6/5,6/5)$, $T=114/25$, $L=361/2$, $A=1225/24$, and
\[
\begin{array}{c|rrrrrrr}
i&4&6&7&8&9&11&13\\\hline
b_i&-1&8&1&-6&-7&0&0\\
d_i&0&1&0&-12&12&11&-13
\end{array}
\]
Define
\begin{align*}
 B&=\sum_i b_i\log(1-x^2/i^2),&
 D&=L\sum_i d_i\log\frac{i+x}{i-x},\\
 K&=A\log\frac{1-s/(6+x)^2}{1-s/(6-x)^2}.
\end{align*}
Each entry in the following list specifies one reaction through its affine form and weights. Read the first three lines once. For each $\sigma=-1,+1$ in that order, take one pure $y$ form, seven pure $x$ forms in increasing order of $i$, then two mixed forms with $\tau=-1,+1$. This gives $3+2(1+7+2)=23$ entries.
\[
\begin{array}{lrrr}
\toprule
\ell_j&u_j&v_j&w_j\\\midrule
1&478&0&0\\
1+5x/6&0&0&1\\
1-5x/6&0&0&-2\\
1+\sigma y&-114&0&0\\
1+\sigma x/i&25b_i&\sigma(38d_i-98\,\mathbf1_{i=6})&0\\
1+\sigma x/6+\tau y/6&0&49\sigma&0\\\bottomrule
\end{array}
\]
The weight 478 makes $u\one=0$ without changing $u\log\ell$, since $\log 1=0$. The forms $1\pm5x/6$ and $1\pm y$ define the rectangle, on which all other forms are positive. Each mixed pair has product $(1+\sigma x/6)^2(1-s/(6+\sigma x)^2)$. The correction at $i=6$ cancels the square. Since $38TA/L=49$, the output scales in Lemma~\ref{lift} are $(\alpha,\beta)=(25,38/L)$. For the matrices in Appendix~\ref{data}, multiplication gives $N\F=0$, $CY^\top=0$, $C\one=(0,0,-1)^\top$. The minors given there verify the remaining ranks.

\subsection{Three minima and the order of their boundary values}
Put $t=x^2$, $e=36/25$ and let $P_B,P_D,P_*$ be products of $i^2-t$ over the nonzero supports of $b_i,d_i$ and their union, respectively. Multiplication gives
$\prod(1-i^{-2})^{b_i}=\prod((i+1)/(i-1))^{d_i}=1$.
Thus $B,D$ vanish at $-1,0,1$ by parity. With $p_0=t^3-119t^2+3436t-1152$, differentiation yields
\begin{align*}
 B'/x=b(t)&=\sum_i\frac{-2b_i}{i^2-t}=\frac{10(t-1)p_0}{P_B},\\
 D'=d(t)&=\sum_i\frac{361i d_i}{i^2-t}
 =\frac{-10830t(t-1)(t^2-100t+43)}{P_D}.
\end{align*}
On $[0,e]$, $p_0'\ge3436-238e>0$ and $p_0(0)<0<p_0(1)$. Write $\gamma^2$ for its unique root there, $\gamma>0$. For $x>0$, $B$ increases up to $x=\gamma$, decreases to zero at $x=1$ and then increases again. Thus $B(\gamma)>0$, and $B$ is nonnegative with just the three indicated zeros, double by the simple factors of $B'$. As $D'$ vanishes there, $\eta=D/B$ extends smoothly.

Write $Q=(169-t)(121-t)p_0$. After cancellation,
\[
 R=\frac{D'}{B'}=x r(t),\qquad
 r(t)=\frac{-1083(t^2-100t+43)(16-t)(49-t)}{Q}.
\]
In particular $r(1)=1$ and $\eta(a)=a$ at all three nodes by the limits of $R$. The two polynomial identities used below are
\begin{equation}\label{cert}
 R'=\frac{1083\,W_0(t)}{Q^2},\qquad
 G(x,0)=d(t)-\frac{1225tb(t)}{(36-t)^2}
 =\frac{10t(t-1)^2H(t)}{P_*(36-t)^2}.
\end{equation}
Appendix~\ref{data} gives the coefficients and proves $W_0,H>0$.

For $x$ in $(0,\gamma),(\gamma,1),(1,6/5)$ use respectively the common zero $a=0,1,1$. Cauchy's mean value theorem gives $\eta(x)=R(\xi)$ for some $\xi$ strictly between $a$ and $x$. No segment crosses a pole. Since $R'>0$, the difference $R(x)-\eta(x)$ has the sign of $x-a$, also the sign of $B'(x)$. Hence $\eta'=(B'/B)(R-\eta)>0$ on those intervals. Continuity at the joins and oddness give strict increase throughout $I$.

\subsection{Interior order}
Since $|t-1|\le1$,
\[
 |B'|\le 12(e^3+119e^2+3436e+1152)/P_B(e)<1/1000.
\]
For $s>0$,
\[
 K_x=2As\sum_{\pm}\frac{1}{(6\pm x)((6\pm x)^2-s)}
 \ge\frac{4As}{(36/5)^3}>s/2.
\]
For $w=(6\pm x)^2$, the absolute derivative of $(1-s)/(w-s)$ is at most $1/(w-1)<1/22$. Consequently
$|(1-s)K_s-K_s(x,0)|\le 2As/22<5s$.
By \eqref{cert}, $G\ge G(x,0)+(T/2-5/1000)s>0$.

Lemmas~\ref{order} and \ref{lift} now give $(p,d)=(3,2)$. At unit rates the target is $(0,0)$. The three points have $x=-1,0,1$, $y=0$, and respective flux scales $\rho=6/121,1,66$. All have Jacobian rank 18. The single rate vector $\kappa=\ell(0,1/2)$ gives the regular pair $(0,\pm1/2)$, each of rank 20. Precisely the log rates in $\ker u\cap\ker v$ give three points, a space of dimension 21. This proves sharpness in Theorem~\ref{obstruction} and Corollary~\ref{threshold}.
\scope{\texttt{counterexample} and \texttt{exceptional\_rates} use the integer matrices in Appendix~A. The maxima range over all independent positive rates. The flux scales above are exact calculations.}

\section{An arbitrary number of singular states}\label{family}
Fix $k\ge3$ and set $a_i=(2i-k-1)/(k+1)$ for $1\le i\le k$,
$P(x)=\prod_i(x-a_i)^2$. Work on $|x|,|y|<1$ with $T=1$. We first prove existence for sufficiently small rational $h>0$. Appendix~\ref{size} gives an explicit choice and controls the graph size.

\subsection{Prescribing the common zeros}
We need a sum of logarithms that vanishes \emph{exactly} at all the prescribed nodes. Even a small displacement of one minimum could separate the target values. The direction $(-a_i,1)$ is useful because shifting $(t,v)$ by $h(-a_i,1)$ changes $t+vx$ by $h(x-a_i)$. Taking two differences in this direction supplies a factor $(x-a_i)^2$. We do this for every node.

Write $\Delta_v f(p)=f(p+v)-f(p)$. On the variables $(t,v)$ form
\[
 F_h(u,x)=-\frac{1}{h^{2k}(2k-1)!}
 \left[\prod_i\Delta_{h(-a_i,1)}^2\log(t+vx)\right]_{(t,v)=(1,u)}.
\]
Integrating each difference once and using the $2k$th derivative of the logarithm gives $F_h=P A_h$ with
\[
 A_h(u,x)=\int_{[0,1]^{2k}}
 \big[1+ux+h\sum_i(x-a_i)(r_i+r_i')\big]^{-2k}\,\dd r\,\dd r'.
\]
For $0\le u\le h$ and $|x|\le1$ the bracket is at least $1-(4k+1)h$. The integral is positive and smooth through $h=u=0$. Take
\[
 B=hF_h(0,x),\qquad D=\frac{F_h(0,x)-F_h(h,x)}{2k},\qquad
 \eta=\frac{-\int_0^1\partial_u A_h(\theta h,x)\,\dd\theta}{2k A_h(0,x)}.
\]
Then $D=\eta B$, and $B$ has precisely the desired double zeros. Since $A_0(u,x)=(1+ux)^{-2k}$, $\eta\to x$ smoothly on the closed interval and $B'\to0$. At each node $\eta(a_i)=D''(a_i)/B''(a_i)$ is rational by differentiating the original affine logarithms.

\subsection{Matching the slopes}
Matching the zeros fixes the exceptional fibre. To order nearby fibres we also need $K_s(a_i,0)=\eta(a_i)$ exactly. We build a basis whose $s$-derivatives approach $1,x,\ldots,x^{k-1}$, so that these $k$ conditions become an interpolation problem. Define
\begin{align*}
 L_h(u,x,s)&=-h^{-2}\log\left(1-\frac{h^2s}{(1+ux)^2}\right)
 =\int_0^s\frac{\dd t}{(1+ux)^2-h^2t},\\
 H_j(x,s)&=\frac{(-1)^j}{h^j(j+1)!}\Delta_h^j L_h(0,x,s),\qquad 0\le j<k .
\end{align*}
The last differences act on $u$. Dividing by $h^j$ averages the $j$th derivative at $u=h\sum_{\ell=1}^j r_\ell$ over a unit cube. At $h=u=0$ the derivative is $(-1)^j(j+1)!sx^j$. The integral with denominator bounded away from zero thus gives smooth convergence $H_j\to sx^j$ on the closed rectangle, including $s=0,1$.

Choose $K=\sum_{j=0}^{k-1}c_j H_j$ by requiring
\[
 K_s(a_i,0)=\eta(a_i)\qquad(1\le i\le k).
\]
The rational matrix tends to the invertible Vandermonde $(a_i^j)$, so for small rational $h$ the solution is rational and tends to the coefficient vector of $x$. Hence $K(x,0)=0$ and $K\to sx$ in $C^2$.

The reason for exact interpolation is visible in the derivative at $s=0$. With $E=\eta-K_s(\cdot,0)$, off the nodes we have
\[
 \frac{G(x,0)}{B(x)}=\eta'(x)+
 \left(\sum_i\frac{2}{x-a_i}+\frac{\partial_x A_h(0,x)}{A_h(0,x)}\right)E(x).
\]
An arbitrarily small nonzero error at a node would give a pole with opposite signs on its two sides. Instead $|E(x)/(x-a_i)|\le\|E'\|_\infty$ for every $i$. The right side tends uniformly to one for fixed $k$. At a node $B'=D'=0$, hence $G(x,0)=0$. Moreover
$G_s=K_{xs}-B'\partial_s[(1-s)K_s]\to1$ uniformly. Thus $G>0$ for $s>0$ and $\eta'>0$. Lemma~\ref{order} applies.

\subsection{Realizing the map}
Expand $U,V$ as rational linear combinations of affine logarithms. For $L_h$ use the forms $1+ux\pm hy$ and $1+ux$, and for the boundary use $1\pm y$. Keep the actual intercepts of the shifted forms. Add a constant 1 with weights balancing both row sums, and unused $1\pm x$. All forms together define exactly the open square by the bounds above. We need nonzero reaction vectors and distinct sources. To ensure both, duplicate each form and split its weights equally between the copies. This leaves the two outputs unchanged. Use the actual coefficient triples as rows of $\F$, and the two weight rows as $u,v$. On the two copies indexed $i,j$ of $1+x$ put $w=e_i^\top-2e_j^\top$. Since those copies carry zero weight in $u,v$, we get $C\one=(0,0,-1)^\top$ and a strictly positive vector $d_0=\one+e_i\in\ker C$. Adding multiples of $d_0$ will let us make all complex entries positive. The coordinate forms give $\rank\F=3$, while the regular pair proves independence of the first two log rows. The sum of $w$ supplies the third rank.

For $m$ forms take integer row bases over $\mathbb Q$ of $\ker\F^\top$ and $\ker C$ as $N$ and $Y$, including $d_0^\top$ in $Y$. Add positive integer multiples of this row to the others and scale the special row until $Y,Y+N$ are strictly positive. These operations preserve the bases. No column of $N$ vanishes since deleting any affine row preserves rank by duplication. Equal sources would put $e_p-e_q$ for $p\ne q$ in the row span of $C$. Its zero sum excludes $w$, and the two remaining rows are constant on each duplicate pair, a contradiction. Lemma~\ref{lift} gives the claimed counts and exceptional subspace, including the $k$ unit-rate points. Proposition~\ref{preserve} transfers these counts to every positive total. Appendix~\ref{size} refines the construction to achieve the $O(k^7)$ size bound.

Expanding the $k$ second differences gives $3^k$ terms before we collect equal forms. Since $a_i$ is affine in $i$, a term shifted $n_i\in\{0,1,2\}$ times in direction $i$ depends only on $\sum n_i$ and $\sum i n_i$. There are at most $(2k+1)(k(k+1)+1)$ pairs for each $F_h$. Collect their weights using $\prod_i(1-\xi\zeta^i)^2$. Only $k$ shifts of $L_h$ are needed across all $H_j$. Duplication still gives $m=O(k^3)$ and $n=m-3$.

\section{Preserving the count at fixed total}\label{conserve}
One extra species suffices to conserve the sum of concentrations if we allow complexes of high order. Requiring exactly two distinct species on each side takes more work. For a full-rank base system add a reference species $R$ and pad every complex with $R$ to the same order $D_*$, the largest original order. Write $X_i=Rz_i$. The old rows are $R^{D_*} f_\kappa(z)$ and the last row is minus their sum. The stoichiometric image is the zero-sum hyperplane by projection. At any positive total $M$, the inverse chart is $R=M/(1+\sum z_i)$. At a zero the derivative of the common factor contributes nothing. Dropping the redundant output row therefore preserves restricted nullity. This gives 21 species and 23 reactions at order 49 in Section~\ref{literal}.

\begin{prop}\label{preserve}
For a full-rank network with nonempty sources, nonzero reaction vectors and a regular positive witness, one can instead use only complexes of two distinct species. For all independent enlarged rates and each $M>0$ the positive equilibria correspond bijectively, with equal restricted nullities, to those of the base at effective rates. The map of log rates is linear and onto.
\end{prop}
\paragraph{Idea of the proof.}
Represent each source monomial by one concentration ratio up to a rate-dependent factor. Then use one flux to make all the changes prescribed by its reaction column.
\scope{\texttt{preservation} proves the transfer for arbitrary independent positive rates. The formal construction also permits zero reaction vectors in the base. It uses fresh intermediates and does not optimize their number.}
\begin{proof}

Write each non-reference concentration as $R$ times its ratio to $R$. Every reaction below has two reactants, so dividing the balances by $R^2$ leaves products of ratios, with the reference ratio equal to 1. Use fresh species at each step unless reuse is specified. Every arrow has a separate positive rate.

\paragraph{Products.}
Introduce $X_1+R\rightleftarrows X_1+H$, so the ratio of $H$ to $R$ is constant at equilibrium. Later uses of $H$ are catalytic. To represent $A^2$ we cannot use $A+A$, since the reactants must be distinct. Instead we make a proportional copy $W$ of $A$ using
$A+R\to A+W$, $W+H\to R+H$.
For distinct inputs $A,B$ use
\[
 A+B\to A+G,\qquad G+R\to B+R.
\]
The signed imbalance is $d_G=k_1 AB-k_2G$ in ratio notation. For a square use a copy as the first input. Build the source monomials by an acyclic list of multiplications, reusing partial products as desired.

The raw balances need not be triangular. Each operation adds $d_G$ to the $G$ row and $-d_G$ to the $B$ row. In reverse construction order add the corrected $G$ row to the $B$ row. This invertible operation cancels the latter contribution including when $B$ is itself a product. The corrected product equations are precisely $d_G=0$. The copy and constant equations already have the required form. Thus the final representative $G_j$ of each source has ratio $\lambda_j z^{Y_j}$, with $\lambda_j$ a positive Laurent monomial in rates. For a single factor use that factor directly.

\paragraph{Column fluxes.}
For column $j$ create $G_j+R\to G_j+T_0$ with rate $a_j$. List the negative and positive units of the column separately, repeating species by absolute multiplicity. Pad the shorter list with $R$. For successive pairs $(A_i,B_i)$ use
\[
 T_i+A_i\to T_{i+1}+B_i.
\]
If the column produces any species, put one such output last. We can then replace the final transport species by $R$ because the other product is distinct from $R$. In a pure loss column that shortcut would produce $R+R$. We instead finish with $T_{\rm last}+H\to R+H$. The inputs and outputs within each complex are distinct. All transports have a single loss with positive coefficient at fixed $z$. Solving in order makes the flux on each step $a_j\lambda_j z^{Y_j}$. Summing its changes on old species gives exactly column $j$ times that flux. Consequently the reduced field has rates $\kappa_j=a_j\lambda_j$. The $a_j$ give an identity block on log rates. No transport rate needs to be fixed.

\paragraph{Nullity and class.}
At fixed $z$ the corrected auxiliary system has a unique positive solution. Its derivative in the auxiliary variables is triangular with nonzero diagonal, starting with the negative backward rate times $z_1$ in the $H$ row. On the simplex of total $M$, write $v$ for all non-reference ratios. Its chart inverse is $R=M/(1+\sum v_i)$ with concentrations $Rv_i$. Projection off the $R$ row is an isomorphism on the zero-sum hyperplane. At a zero, changing coordinates, scaling the field and correcting rows preserve nullity on that hyperplane. Eliminating auxiliary variations by the invertible block leaves exactly the derivative of the reduced field by implicit differentiation. Thus the nullity agrees with the base nullity.

It remains to check that no extra conservation law splits the simplex into smaller classes. Every reaction preserves the total, so the enlarged stoichiometric image lies in the zero-sum hyperplane. Lift the regular witness using surjectivity of the rate map. The derivative on the hyperplane is then onto it, forcing equality of image and hyperplane. Hence the simplex is the entire positive class for every total, as required.
\end{proof}

\subsection{The explicit conservative example}
For the 23 columns, represent sources as words in $X_1,\dots,X_{20}$. At each step replace the pair with the largest number of disjoint occurrences summed over words, preferring unequal inputs and then lexicographic order of the sorted names (decimal suffixes treated as strings). Replace all its disjoint occurrences by the next $G$ and reuse copies for repeated squares. This needs 5 copies and 146 products. The paths use 94 transport species. Together with the 20 original species, $R$ and $H$, this gives $20+2+5+146+94=267$ species and 421 arrows. The supplement specifies their order and verifies rank 266 directly. At unit rates, setting all ratios to one solves the equations. The restricted corank is two. The exceptional set in log rates is the inverse image of the two independent constraints under a surjective linear map, so it has dimension 419, with total free.
\scope{\texttt{shared\_example} checks the 421 distinct, nontrivial arrows, rank, both capacities at every positive total and the unit equilibrium with its restricted corank. Appendix~\ref{formal} explains the column order.}

\section{What a parameter scan sees}\label{scans}
Varying one rate brings a regular pair together at just one of the three singular equilibria (Section~\ref{single}). Where should we look for pairs near the other two, and how often will a random perturbation find a pair?

\subsection{Changing one rate}\label{single}
In Section~\ref{literal} set all rates to one except $\kappa_4=\lambda>0$. The fourth form $1-y$ has weights $(-114,0,0)$, giving $(U,V)=(-T\log\lambda,0)$. For $\lambda<1$, $x=0$ and $y=\pm\sqrt{1-\lambda}$ solve both equations and Lemma~\ref{order} excludes any other $x$. At $\lambda=1$ there are three singular states. For $\lambda>1$ the first target coordinate is negative, so there are no positive equilibria. Only the central state is approached by the pair.
\scope{\texttt{one\_rate} gives both counts on the entire positive slice of the 23-reaction network. The displayed formula identifies the two branches.}

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/slice.pdf}
\caption{One varying rate. Panels A and B give normalized flux coordinates. The two regular branches coincide in A. Red points are singular states, with all three projecting to the same point in B. Panel C shows the central branches at total 267. The two isolated values of $X_1$ lie outside its vertical range (Table~\ref{states}). Colours carry no stability information.}\label{slice}
\end{figure}

In the enlarged network vary only reaction 323 (the fourth trigger in \texttt{shared\_example}),
$G_{144}+R\to G_{144}+T_{4,0}$.
All product factors then equal one and only effective rate 4 changes. At unit rates and total 267 the central state has every concentration equal to one. The other two have substantially different ranges. Varying total scales all concentrations proportionally.

\begin{table}[htbp]
\centering
\caption{Dimensionless concentrations at total 267, rounded to six decimals. Extrema are over all species. The equilibrium coordinates $x,y$ and rates are exact.}\label{states}
\begin{tabular}{rrrrrr}
\toprule
$\lambda$&$x$&$y$&Minimum&Maximum&$X_1$\\\midrule
0.99&0&0.1&0.820694&1.181157&0.924493\\
0.99&0&$-0.1$&0.829474&1.214441&1.087674\\
0.9999&0&0.01&0.980629&1.017651&0.991944\\
0.9999&0&$-0.01$&0.982455&1.019720&1.008177\\
0.999999&0&0.001&0.998047&1.001760&0.999189\\
0.999999&0&$-0.001$&0.998241&1.001956&1.000812\\\midrule
1&$-1$&0&0.019529&5.065666&4.342000\\
1&0&0&1.000000&1.000000&1.000000\\
1&1&0&0.020444&3.046511&0.029114\\\bottomrule
\end{tabular}
\end{table}
The reactions are a mathematical construction. Conservation of a single total does not imply detailed balance or establish a chemical implementation.

\FloatBarrier
\subsection{Three narrow regions}
For the 20-species network define $\beta_a=B''(a)/2$, $\mu_a=\eta'(a)$ and $w_a=\mu_a/\sqrt{\beta_a}$ at $a=-1,0,1$. Taylor expansion gives
$\mu_a=(D'''(a)-aB'''(a))/(6\beta_a)$, hence
\[
\begin{array}{crrr}
a&\beta_a&\mu_a&w_a\ \text{(rounded)}\\\hline
\pm1&361/2116800&141299/151620&71.36231\\
0&5/127008&760627/736164&164.67501
\end{array}
\]
For sufficiently small $c>0$, the sublevel set consists of three closed intervals by the monotonicity of $B$ and its positive endpoint limits. Inverting at a double minimum gives endpoints $x_{a,\pm}=a\pm\sqrt{c/\beta_a}+O(c)$. By continuity and strict order the exact attainable intervals have endpoints
\[
 V_{a,\pm}(c)=c\eta(x_{a,\pm})=ac\pm w_a c^{3/2}+O(c^2).
\]
Their interiors give two regular points each and their boundaries one singular point. The separation is of order $c$, the widths of order $c^{3/2}$. Thus each of the three singular states is locally accessible by a regular pair, yet no pair of these regions overlaps.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/intervals.pdf}
\caption{Attainable second coordinates at fixed $U=c$. Solid boundaries are obtained by solving $B(x)=c$ by bisection and evaluating $V=D(x)$. Dashed lines are $V=ac$. Panel B enlarges both axes by a factor of 1000. The first barrier $B(\gamma)\simeq5.9884\times10^{-6}$ lies beyond panel A.}
\end{figure}

\paragraph{Which directions recover a pair?}
The interval formula distinguishes the one-rate experiment from a generic scan. Along a ray $V=bc$ with fixed $b$, divide the endpoint inequalities by $c$. For all sufficiently small $c>0$ the ray meets a regular pair precisely when $b\in\{-1,0,1\}$. Indeed each rescaled interval shrinks to its own slope and contains that slope in its interior. More generally, along $V=ac+tc^{3/2}$ the pair persists if $|t|<w_a$ and is absent if $|t|>w_a$, for fixed $t$ and small $c$. At equality one must retain higher terms or use the exact contacts. The direction selected by reaction 323 has $b=0$, explaining why the other two states are missed on both sides of the critical rate.

\scope{\texttt{scan\_geometry} proves the direction and transverse threshold criteria for the original network. The leading width follows in Lean from the quadratic limit of $B$ and the cubic limit of $D-aB$. The stronger $O(c^2)$ remainder above uses Taylor expansion.}

\subsection{Independent Gaussian log rates}
For $\sigma>0$, let the 23 original log rates be independent $N(0,\sigma^2)$ variables. The target is $\sigma(P,Q)$ where $P,Q$ are independent centred normals with standard deviations $A_0=\sqrt{443226}/25$ and $B_0=(19/4)\sqrt{1686068}$, since the unscaled rows $u,v$ have diagonal Gram matrix with entries $443226,1686068$. Three states have probability zero. With $f$ the density of $(P,Q)$,
\[
 \lim_{\sigma\downarrow0}\frac{\Pr(\text{regular pair})}{\sqrt{\sigma}}
 =2\sum_a w_a\int_0^\infty t^{3/2}f(t,at)\,\dd t
 \simeq 2.349931 .
\]
Indeed choose $c_0>0$ small enough for the three intervals above. At $P=t$ with $0<\sigma t<c_0$, their lengths in $Q$ divided by $\sqrt\sigma$ are bounded by $C t^{3/2}$ and converge to $2w_a t^{3/2}$, with endpoints tending to $at$. The marginal Gaussian in $t$ times this bound is integrable up to a constant. The omitted upper tail is exponentially small. Dominated convergence gives the integral, evaluated using $\int_0^\infty t^{3/2}\exp(-bt^2)\,\dd t=\Gamma(5/4)/(2b^{5/4})$. This asymptotic concerns the original independent log rates only.
\scope{\texttt{gaussian\_scan} starts with 23 independent Gaussian log rates and proves the zero probability and the integral limit. The value $2.349931$ is a numerical evaluation.}

\appendix
\clearpage
\section{Arithmetic for the 20-species example}\label{data}
The following two lists give the source matrix $Y$ and product matrix $Z$, in that order. Each line is one species, each column one reaction in the affine order of Section~\ref{literal}. With one-based indices, the first 20 columns of $N$ have determinant $12936$. Removing columns $3,19,23$ from $Y$ gives determinant $-120050$. The constant and pure coordinate rows prove $\rank\F=3$, and $u,v,w$ are independent by inspection.
\begin{center}
{\fontsize{9}{10.2}\selectfont\ttfamily\begin{tabular}{@{}r@{\quad}l@{}}
Y & \verb|  1  2  3  4  5  6  7  8  9 10 11 12 13 14 15 16 17 18 19 20 21 22 23|\\\midrule
1 & \verb|  1  2  1  1  2  1  2  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1|\\
2 & \verb|  1  0  0  1  1  1  1  1  1  1  1  0  2  1  1  1  1  1  1  1  1  1  1|\\
3 & \verb|  2  0  0  1  2  2  2  2  2  2  2  2  2  3  2  2  2  2  2  2  2  2  2|\\
4 & \verb|  1  0  0  1  0  1  1  1  1  1  1  1  1  1  2  1  1  1  1  1  1  1  1|\\
5 & \verb|  1  0  0  1  1  1  0  1  1  1  1  1  1  1  1  1  2  1  1  1  1  1  1|\\
6 & \verb|  2  0  0  2  2  2  1  2  1  2  2  2  2  2  2  2  2  3  2  2  2  2  2|\\
7 & \verb|  2  0  0  2  1  2  2  1  2  2  2  2  2  2  2  2  2  2  3  2  2  2  2|\\
8 & \verb|  1  0  0  1  1  1  1  1  1  2  1  1  1  1  1  1  1  1  1  2  1  1  1|\\
9 & \verb|  1  0  0  1  1  1  1  0  1  0  2  1  1  1  1  1  1  2  1  1  1  1  1|\\
10 & \verb|  1  0  0  1  1  1  1  1  1  1  2  1  1  1  1  1  1  1  1  1  2  1  1|\\
11 & \verb|  1  0  0  1  1  1  1  1  1  1  1  2  1  1  1  1  1  1  1  1  1  2  1|\\
12 & \verb|  1  2  1  1  1  1  1  1  1  1  1  2  1  1  1  1  1  1  1  1  1  1  2|\\
13 & \verb|  2  0  0  2  2  1  3  2  2  1  2  2  1  2  2  2  2  2  1  2  2  3  2|\\
14 & \verb|  1  0  0  1  1  1  0  1  2  0  1  1  0  1  1  2  1  1  1  1  1  2  1|\\
15 & \verb|  1  2  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1  1|\\
16 & \verb|  3  0  0  3  1  2  2  3  2  2  2  2  2  3  2  2  3  3  2  2  2  2  2|\\
17 & \verb|  1  0  0  1  0  3  3  3  2  2  2  2  2  1  1  3  4  3  2  2  2  2  2|\\
18 & \verb|  2  2  1  2  3  4  4  3  3  0  1  3  4  2  2  3  3  3  3  6  6  2  3|\\
19 & \verb|  6  2  1  6  6  0  6  7  6  6  6 10  9  6  6 12  6  5  6  6  5  3  2|\\
20 & \verb| 13  2  1  1  7  2  6 10 11  7  7  7  7  0  8  2  7 10 11  7  7  7  7|\\
\end{tabular}\par}\smallskip
{\fontsize{9}{10.2}\selectfont\ttfamily\begin{tabular}{@{}r@{\quad}l@{}}
Z & \verb|  1  2  3  4  5  6  7  8  9 10 11 12 13 14 15 16 17 18 19 20 21 22 23|\\\midrule
1 & \verb|  1  1  0  2  2  1  2  1  1  1  1  1  1  2  1  1  1  1  1  1  1  1  1|\\
2 & \verb|  1  0  0  0  2  1  1  1  1  1  1  0  2  0  2  1  1  1  1  1  1  1  1|\\
3 & \verb|  2  0  0  0  2  3  2  2  2  2  2  2  2  2  2  3  2  2  2  2  2  2  2|\\
4 & \verb|  1  0  0  0  0  1  2  1  1  1  1  1  1  0  2  1  2  1  1  1  1  1  1|\\
5 & \verb|  1  0  0  0  1  1  0  2  1  1  1  1  1  0  1  1  2  2  1  1  1  1  1|\\
6 & \verb|  0  1  1  2  2  2  1  2  1  2  2  2  2  2  2  2  2  3  2  2  2  2  2|\\
7 & \verb|  3  0  0  2  1  2  2  0  2  2  2  2  2  2  1  2  2  3  3  2  2  2  2|\\
8 & \verb|  1  0  0  0  1  1  1  1  2  2  1  1  1  0  1  1  1  1  2  2  1  1  1|\\
9 & \verb|  1  0  0  0  1  1  1  0  1  1  2  1  1  0  1  1  1  2  1  2  1  1  1|\\
10 & \verb|  1  0  0  0  1  1  1  1  1  1  3  1  1  0  1  1  1  1  1  1  3  1  1|\\
11 & \verb|  1  0  0  0  1  1  1  1  1  1  1  2  2  0  1  1  1  1  1  1  1  3  1|\\
12 & \verb|  1  1  0  1  1  1  1  1  1  1  1  3  1  1  1  1  1  1  1  1  1  1  3|\\
13 & \verb|  2  0  0  2  2  0  3  2  2  1  2  3  1  2  2  3  2  2  1  2  2  2  2|\\
14 & \verb|  2  0  0  1  2  0  0  1  2  0  1  0  0  1  0  2  1  1  1  1  1  3  1|\\
15 & \verb|  2  1  1  1  0  1  1  1  1  1  1  0  1  1  2  1  1  1  1  1  1  2  1|\\
16 & \verb|  4  0  0  3  1  2  2  3  0  2  2  3  2  3  2  2  3  3  3  2  2  1  2|\\
17 & \verb|  0  0  0  1  0  3  3  3  2  2  2  3  1  2  1  3  4  3  2  2  2  4  0|\\
18 & \verb|  3  1  1  2  3  5  0  3  3  0  1  3  4  2  2  3  6  3  3  6  6  2  3|\\
19 & \verb|  7  1  1  6  6  1  6  7  6  0  6 10  9  6  6 12  6  5  6 11  5  3  2|\\
20 & \verb| 14  1  1  1  7  3  6 10 11  7  0  7  7  0  8  2  7 10 11  7 13  7  7|\\
\end{tabular}\par}\smallskip

\end{center}
\noindent Since $R(x)=xr(x^2)$, we have $R'(x)=r(t)+2tr'(t)$. For \eqref{cert}, put $J=Qr$ and expand
\begin{align*}
1083W_0&=JQ+2t(J'Q-JQ'),\\
10t(t-1)^2H&=P_*\big((36-t)^2d(t)-1225tb(t)\big).
\end{align*}
The coefficient lists in descending powers are
\begin{align*}
 W_0:\ &1,\ -86,\ -71065,\ 17231696,\ -1598326945,\ 69272853522,\\
 &-1290572875719,\ 6248130586932,\ -3358231449152,\ 794161944576,\\
 H:\ &-1083,\ 254363,\ -21449361,\ 797869821,\ -11650841156,\ 18459455616.
\end{align*}
For $0\le t\le3/2$ drop positive terms above degree two in $W_0$ and bound negative ones using $t^j\le(3/2)^{j-2}t^2$. This yields
\[
 W_0\ge(68910022068555/16)t^2-3358231449152t+794161944576>0
\]
by discriminant $-2403710815611136234082816$. Dropping positive nonconstant terms in $H$ and evaluating negative terms at $3/2$ gives $H\ge29145410067/32>0$. Both estimates include the endpoints needed in \eqref{cert}.

\section{An effective step and a polynomial graph bound}\label{size}

A bound on the number of reactions in Section~\ref{family} says little about the size of the conservative network. In Proposition~\ref{preserve} a coefficient of magnitude $2^b$ costs at least $2^b$ transport steps. We bound the number of binary digits in each coefficient and show how to replace these steps by $b$ doublings, each costing three reactions.

\subsection{Choosing the step}
Take $h=2^{-32k}$, $r_0=1/(1024k^2)$. To bound Taylor coefficients allow the step to be complex of modulus at most $r_0$ and $|x|,|s|\le2$. At $u=\theta h$, $0\le\theta\le1$, the bracket defining $A_h$ differs from 1 by at most $7kr_0$. For inverse powers through $2k+1$ the deviation is bounded by
\[
 (1-7kr_0)^{-2k-1}-1<1/20,
\]
using $-\log(1-z)\le z/(1-z)$ for $0\le z<1$. Thus $|A_h-1|\le1/20$ and $|\eta|\le 2(21/19)<3$ by its integral. In the derivative average for $H_j$ each centre has $|u|\le kr_0$. Within radius $1/4$ of it $|1+ux|>0.49$, so the straight segment integral gives $|L_h|\le16$. Cauchy's estimate gives $|H_j|\le16\cdot4^j$. The integral formulas are holomorphic through step zero.

At the stated real step, summing the geometric Taylor tail starting at degree one bounds both $|\eta-x|$ and $|H_j-sx^j|$ by
$\epsilon=32\cdot4^kh/r_0=2^{15}k^2 2^{-30k}$.
On the real rectangle Cauchy estimates with radius one give the same bound for first and mixed first derivatives and twice it for pure second derivatives.

For $V_0=(a_i^j)$ the infinity norm of the inverse is bounded by the sum of coefficient one-norms of the Lagrange polynomials, hence by
\[
 \sum_{i=1}^k\frac{(k+1)^{k-1}}{(i-1)!(k-i)!}
 =\frac{2^{k-1}(k+1)^{k-1}}{(k-1)!}\le12^k.
\]
Here we used the spacing $2/(k+1)$ and $n!\ge(n/\mathrm e)^n$. The matrix perturbation has norm at most $k\epsilon$. Since $k12^k\epsilon<1/2$, the geometric inverse series bounds the new inverse by $2\cdot12^k$. The interpolation column for the linear monomial differs from the prescribed slopes by at most $2\epsilon$. Thus $\|c-e_1\|_\infty\le4\cdot12^k\epsilon$, where index 1 denotes the linear monomial. On the complex bidisc,
\[
 |K-sx|\le\delta=\epsilon+4k12^k\epsilon(2^k+\epsilon)<1/(1000k).
\]
For both scalar checks one can replace $2^k+\epsilon$ by $2^{k+1}$. Substitute $k=3$ and note that successive term ratios after multiplying by $k$ are at most $(4/3)^6\,24/2^{30}<1$.

On the real interval $|\partial_x A_h(0,x)|\le1/20$ by Cauchy's estimate on $A_h-1$, so the logarithmic derivative has magnitude below 2. Since $|P|\le4^k$ and $|P'|\le k4^k$, $|B'|\le h4^k(2k+2)<1/100$. The error bounds give $\eta'>0$ and, off the nodes,
\[
 G(x,0)/B\ge1-\epsilon-(2k+2)(\epsilon+\delta)>1/2.
\]
Also $K_{xs}\ge1-\delta>1/2$ and $|\partial_s[(1-s)K_s]|\le1+3\delta<2$. Hence $G_s>0$ everywhere required.

\subsection{Bit lengths of the integer lift}
Each shifted affine coefficient has $O(k)$ bits and the absolute grouped weights before the common prefactor are at most $4^k$ by the binomial expansion. At a fixed node every argument in the two differences is $1+hb/(k+1)$ with integral $|b|=O(k^2)$. In the second derivatives one can clear the squares of these $O(k^2)$ possible denominators together in $O(k^3)$ bits. The slopes of the forms have a common dyadic denominator, and the prefactors involving $h^{2k}$ and factorials cost $O(k^2)$ bits. Summing polynomially many terms and taking the ratio gives $O(k^3)$ bits for $\eta(a_i)$.

Each interpolation row uses only the $k$ rational values $(1+\ell h a_i)^{-2}$, $0\le\ell<k$, integral powers of $h^{-1}$ and divisors of $k!$. Clearing the row with its right side costs $O(k^3)$ bits. Hadamard's inequality and Cramer's rule then give numerators and a common denominator of $O(k^4)$ bits. Using the common denominator, factorials and powers of two in the expansions preserves this bound for both log rows, including their balancing entries.

For either three-row matrix $\F^\top,C$, choose three pivot columns. Each other column gives one kernel vector supported on it and the pivots by signed minors after multiplying the entire four-column block by a single common denominator. The vectors are independent by their nonpivot coordinates. This gives $N$ with $O(k)$ bits per entry and an initial source basis with $O(k^4)$ bits. Replace a vector with nonzero coefficient in the basis expansion of $d_0$ by $d_0$. Write the final matrix as
\[
 Y=S_0+q d_0^\top,
\]
where the replaced row of $S_0$ is zero. In each row take $q_i=1+\max_j(|(S_0)_{ij}|+|N_{ij}|)$. Both complexes are positive and the special row is a nonzero multiple of $d_0^\top$. Thus rank is preserved, every $q_i$ has $O(k^4)$ bits and each row of $N$ and of $S_0$ has support at most four.

\subsection{Implementing multiplicities in binary}
Use the ratio operations of Proposition~\ref{preserve}. Compute $\prod_i z_i^{q_i}$ once by repeated squaring and multiplication. For each column use its first or second power according to $d_0$, multiplying in the positive sparse corrections. Build the absolute negative corrections as a separate denominator. If division is needed, use a fresh $C_*$ and
\[
 A+R\to A+C_*,\qquad B+C_*\to B+R .
\]
The two inputs are catalytic and the new ratio is a rate factor times $A/B$. Inputs are original species or computed variables distinct from $R,H$. There are $O(k^3)$ exponents in all, each costing $O(k^4)$ operations. With division rates $\alpha_*,\beta_*$ the new balance is $\alpha_* A-\beta_* B C_*=0$. Its diagonal derivative $-\beta_* B$ never vanishes at positive ratios. None of the rates used to create the column fluxes enters these products or quotients. They still give an identity block in the map of log rates.

For example, a coefficient of 13 calls for three contributions of sizes $8,4,1$ times the column flux. We can generate them from three branches with respectively three, two and zero doublings.

For each column create the incoming flux once. Produce one branch per set bit of the absolute column entries by repeated splits $T+R\to U+V$ with fresh species. Each child receives the full incoming flux in its own balance. To double a branch, split it and merge by
$U+R\to W+R$ and $V+R\to W+R$ with the same new $W$. Its input is twice the original flux. For bit $b$ repeat doubling $b$ times. Finish a positive contribution by $T+R\to X_i+R$ and a negative one by $T+X_i\to U+R$ followed by $U+H\to R+H$.

For a negative contribution the two terminal fluxes agree at equilibrium. The first consumes $X_i$, and the second removes the carrier without changing any original species. Each transport has a single positive loss coefficient at fixed old ratios. Incoming sums involve only earlier transports, so triangular solution and the Schur complement still apply. Fresh names ensure distinct species within each side. The transport chains implement the net changes $N=Z-Y$. Each of the $O(k^3)$ rows of $N$ has support at most four, so $N$ has only $O(k^3)$ nonzero entries, each of $O(k)$ bits. Even separate doubling chains therefore use $O(k^5)$ operations. Each operation adds boundedly many species and arrows. If necessary, the last construction in Appendix~\ref{formal} separates repeated arrows at constant cost per arrow. This proves the $O(k^7)$ claim in Theorem~\ref{main} for graph size alone, without a conditioning bound.

\section{How the formal proofs work}\label{formal}

The Lean statements use the namespace \texttt{MassAction.Nondegeneracy}. A class is specified by a reference point $z_0$ and the condition $z-z_0\in S$. This agrees with $Wz=Wz_0$ and also covers empty classes. The capacity definition requires finite fibres, uniform bounds and separate witnesses for the two maxima. In particular the argument cannot count an infinite set as zero.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Mathematical content\\
\midrule
\texttt{full\_rank\_examples} & Theorem~\ref{main}, full rank and cubic bound\\
\texttt{conservative\_examples} & Theorem~\ref{main}, both maxima at every total\\
\texttt{low\_corank\_count}, \texttt{excess\_dimension} & Theorem~\ref{obstruction}, count and Hausdorff dimension\\
\texttt{two\_state}, \texttt{gap\_threshold} & Corollary~\ref{threshold}, including the reaction bound\\
\texttt{counterexample}, \texttt{exceptional\_rates} & Section~\ref{literal}, integer matrices and all positive rates\\
\texttt{preservation} & Proposition~\ref{preserve}, including equality of nullities\\
\texttt{one\_rate}, \texttt{shared\_example} & Sections 6--7, both networks and their rate slices\\
\texttt{scan\_geometry}, \texttt{gaussian\_scan} & Sections 7.2--7.3, directions and noise limit\\
\texttt{rank\_locus}, \texttt{regular\_collision} & Appendix C.1, analytic maps with finite fibres\\
\bottomrule
\end{tabular}
\end{center}

Two choices in the formal proof deserve an explanation. The analytic argument works for general maps with finite fibres. The interpolation argument uses a different family of affine forms, so the bit estimates of Appendix~\ref{size} apply to the construction in Section~\ref{family}.

\subsection{Finite fibres and regular points}

\paragraph{Counting along one line.}
Write the equilibrium equations as $F(x,p)=0$ on an open set, with $F$ analytic and $x$ and $F$ taking values in the same finite-dimensional real vector space. Assume $\dd_pF$ is onto at each zero. For a network one can write $z=z_0+x$ with $x\in S$ and take $p=(z_0,\kappa)$. Varying the rates at fixed positive $z$ gives $N$ times an invertible diagonal matrix, hence the whole space $S$. For a map $f$ between spaces of equal dimension, identify the two spaces by a linear isomorphism and take $F(x,p)=f(x)-p$.

Fix $p$ with finitely many solutions. Around each solution $x_0$ of corank at most one choose a small neighbourhood, disjoint from all the others. At each corank-one solution we need
$\dd_pF(v)\notin\operatorname{im}\dd_xF$.
Each condition excludes a proper subspace of parameter directions. Choose one $v$ satisfying them all.

Why does one direction suffice? Add a scalar variable $t$ and follow the solutions of $F(x,p+tv)=0$. At $(x_0,0)$ this equation has surjective differential, with a one-dimensional kernel. Choose a linear functional $L$ nonzero on that kernel. The analytic inverse function theorem applies to
\[
 H(x,t)=\bigl(F(x,p+tv),L(x,t)-L(x_0,0)\bigr).
\]
Write $(x(s),t(s))=H^{-1}(0,s)$ near zero. This arc is injective. If $t$ vanished identically it would therefore produce infinitely many solutions at $p$. Since $t$ is analytic and nonconstant, both $t(s)$ and $t'(s)$ are nonzero for all sufficiently small $s\ne0$. At such points the state derivative is invertible. Indeed the tangent $(x'(s),t'(s))$ spans the kernel of the first component of $\dd H$, so no nonzero vector of the form $(w,0)$ lies in that kernel.

On each half of the arc, $|t|$ takes every sufficiently small positive value $\epsilon$. The two resulting points contribute two regular solutions across $p+\epsilon v$ and $p-\epsilon v$. If the parameters agree, the states differ by injectivity of the arc. A single $\epsilon$ works for the finitely many neighbourhoods. One of the two parameters accounts for at least half the total.

\paragraph{Dimension without a stratification theorem.}
Let $f$ be an analytic map on an open subset of an $n$-dimensional real vector space, with values in a finite-dimensional real vector space. Assume all fibres are finite. We show that $\{\operatorname{rank}\dd f\le k\}$ and its image have Hausdorff dimension at most $k$.

First, every nonempty open subset contains a point where $\dd f$ is injective. Induct on $n$, the case $n=0$ being immediate. In a ball the derivative cannot vanish throughout, since then $f$ would be constant there. Choose a scalar observation $g=\ell\circ f$ with nonzero differential at some point. A neighbourhood in its level set has injective analytic coordinates from an open subset of dimension $n-1$. Shrink it so that $\dd g$ stays nonzero. By induction the restriction of $f$ to this slice has injective differential somewhere. At that point any vector killed by $\dd f$ is tangent to the slice, hence zero.

Now induct again on $n$. For $k\ge n$ the bound is immediate. Otherwise, on each ball choose a linear map $P$ back to the source that is a left inverse to $\dd f$ at one point of injectivity. The analytic determinant $g=\det\dd(Pf)$ is nonzero there and vanishes wherever $\operatorname{rank}\dd f\le k$. At every zero some derivative is nonzero, by the power series expansion and the identity theorem on the ball. Group the zeros by the integer $j\ge0$ for which all derivatives through order $j$ vanish and $\dd^{j+1}g\ne0$. Near each point of such a group a scalar component of $\dd^jg$ has nonzero differential. Its zero level contains the nearby part of the group. In analytic coordinates on this level, $f$ still has finite fibres and the differential rank can only decrease. Induction bounds the dimension of the part under consideration by $k$. Second countability gives countable covers by these charts and by the original balls. Countable unions preserve the bound, and differentiable maps cannot increase Hausdorff dimension here. This proves both assertions.

\paragraph{Two distinct points force two regular points.}
Suppose source and target have the same dimension $D$, and each fibre has at most one regular point. We claim that $f$ is open. At corank at most one, the arc argument forces the two values of $t$ to have opposite signs. Write $H^{-1}(y,s)=(X(y,s),T(y,s))$ for the inverse above with $F(x,p)=f(x)-p$. At two nearby values of $s$, the signs of $T(0,s)$ are opposite. They persist for all sufficiently small $y$. The intermediate value theorem gives $T(y,s)=0$ between these values, so $f(X(y,s))=p+y$. We can arrange this inside any prescribed neighbourhood of the original state.

For an arbitrary point $x$, choose a small closed ball $K$ about $x$ in the domain with $f(x)\notin f(\partial K)$, possible by finite fibres. Take an open ball $B$ about $f(x)$ missing this compact boundary image. Put $A=f(K)$. The set $B$ meets the interior of $A$ by density of regular points near $x$. If $B$ also meets the exterior of $A$, join an interior point to an exterior point by a segment in $B$. Every sufficiently small parallel translate still joins the interior to the exterior inside $B$, and therefore meets $\partial A\cap B$. Projection along the segment direction maps this part of the boundary onto a set containing an open subset of dimension $D-1$.

But every point of $\partial A\cap B$ has a preimage inside $K$, and that preimage must have corank at least two by the local openness already proved. This is impossible if $D<2$, and otherwise the dimension bound gives at most $D-2$ for the boundary portion. Thus $B\subset A$, proving openness.

If two distinct points map to the same value, choose disjoint open neighbourhoods. Their images overlap in an open set. Choose a regular point in the first neighbourhood mapping into this overlap. Its small regular neighbourhood has open image, so density gives a regular point in the second neighbourhood mapping into that image. This contradicts uniqueness on the regular locus.

For the application to $\pi$, two positive equilibria at the same parameter give two distinct points of $\mathcal I$. Applying the result to $\pi$ gives two regular preimages at one parameter. Their concentrations differ since a concentration and the rates determine the flux. This proves the two-state assertion used in Corollary~\ref{threshold}.

\subsection{A diagonal alternative for the existence argument}

Here is a way to construct the two logarithmic rows without solving a linear
system. It also gives a direct proof of smooth convergence at step zero.
Take $a_i=i/k$ for $0\le i<k$ and put $P(x)=\prod_i(x-a_i)^2$.
Write $s=y^2$. We use a variable intercept $t$, which will eventually be
evaluated at $1$.

Suppose that a sum of logarithms has been written as
\[
 L=\log(1+h^n p(x,s)f(h,x,s,t)),\qquad
 f(0,x,s,t)=c/t^n,
\]
where $n\ge1$, $c\ne0$ is rational, and $f$ is rational over $\mathbb Q$
with a denominator nonzero at $h=0$ for all $t>0$. We can insert any
factor $x-a$ with $a$ rational by taking the difference
$L(t+h(x-a))-L(t)$. Indeed, write $w=h(x-a)$ and
$g=(f(t+w)-f(t))/w$ with the removable singularity filled in.
Subtracting the logarithms gives exactly
\[
 \log\left(1+h^{n+1} p(x,s)(x-a)
   \frac{g}{1+h^n p(x,s)f}\right).
\]
The numerator of the divided difference of a rational function, after
clearing denominators, is divisible by the increment $w$. Equivalently,
we can apply the difference product and reciprocal rules recursively.
Thus $g$ is regular near the same slice and equals $\partial_t f$ there.
The new leading constant is $-nc$. All identities are valid in a
neighbourhood of the zero-step slice, hence uniformly on every fixed
compact set of $(x,s)$ when the intercept tends uniformly to one.

Normalize $L$ at $t=1$ by dividing by $ch^n$. The result is $pU$, with
\[
 U=\frac{f}{c}\,\lambda(h^n p f),\qquad
 \lambda(z)=\frac{\log(1+z)}z,\quad\lambda(0)=1.
\]
In particular $U$ is jointly smooth at $h=0$, equals one there, and
takes rational values at zeros of $p$ for rational inputs. This last
observation lets us do exact interpolation without differentiating
logarithmic sums twice.

Start the horizontal differences with
$\log(t+h(x-a))-\log t$, which has $n=1$, $p=x-a$ and $f=1/t$.
Insert factors until the prefactor is $P$, and insert one more factor $x$
for a second row. Write the normalized results as $PU_A$ and $PxU_D$.
Then set
\[
 B=hPU_A,\qquad D=hPxU_D,\qquad \eta=xU_D/U_A .
\]
These functions satisfy $D=\eta B$ and $\eta(0,x)=x$, where the first
argument is the step. At every prescribed node both factors are rational
for rational steps. Throughout the construction $h$ is chosen positive and
small enough that $U_A>0$.

For vertical terms start with
$\log(t+hy)+\log(t-hy)-2\log t=\log(1-h^2s/t^2)$.
Its data are $n=2$, $p=s$, $f=-1/t^2$. Inserting one factor $x$ gives
$sxU_K$. Separately, for each $i$, insert all factors $x-a_j$ except
$j=i$. Write the resulting normalized term as $s\ell_i(x)U_i$,
where $\ell_i(x)=\prod_{j\ne i}(x-a_j)$. Set
\[
 c_i(h)=\frac{\eta(h,a_i)-a_i U_K(h,a_i,0)}
                  {\ell_i(a_i)U_i(h,a_i,0)},\qquad
 K=s\left(xU_K+\sum_i c_i(h)\ell_i(x)U_i\right).
\]
Only the $i$th correction changes $K_s(a_i,0)$, so these derivatives
agree with the prescribed slopes exactly. The coefficients are rational
for rational steps, smooth near zero, and vanish at zero. Thus $K\to sx$
smoothly, including at the edges of the rectangle.

To see why uniform estimates survive near a node, put
$E=\eta-K_s(\cdot,0)$ and $\varepsilon=\|E'\|_\infty$.
The mean value theorem gives $|E(x)|\le\varepsilon |x-a_i|$ for every $i$.
The product rule now gives $|P'E|\le2k\varepsilon P$, including at zeros.
For small positive steps $|U_A'|\le2U_A$ and $|E|\le2\varepsilon$,
so $|B'E|\le(2k+4)\varepsilon B$. Consequently
$G(x,0)=B\eta'+B'E\ge0$ for all $x$, since $\eta'\to1$ and
$\varepsilon\to0$. Also $G_s\to1$ uniformly. This proves strict
interior positivity.

Every shifted form has the shape $1-hj/k+hm x+dhy$, where
$0\le m\le2k+1$, $0\le j\le 2k^2+k$, and $d\in\{-1,0,1\}$.
Collecting equal forms across all corrections still costs only $O(k^3)$
terms. The boundary logarithms $\log(1\pm y)$ cost two further forms.
This argument concerns existence and the number of forms. It does not by
itself give the explicit step or bit lengths of the separate quantitative
construction.

The formal construction keeps every possible affine form in
each row, including entries of weight zero. Its length is
$M=3(2k+2)((2k+1)k+1)+2$. The full-rank realization in Lean uses
eight additional rows followed by three pivots, giving $m=8+2M+3$
and $n=m-3=24k^3+36k^2+24k+24\le40k^3$ for $k\ge3$.
Section~\ref{family} uses duplication instead. Both constructions have cubic size.

\subsection{The integer matrices in the existence proof}
We can avoid choosing arbitrary kernel bases. Use three pivot forms $1+x,1+y,1$. Let $A$ express the other forms in this basis and write their rescaled log weights as the columns of $-B^\top$, so that $C=(-B^\top\mid I_3)$. Here $B$ is a matrix used only in this subsection. To complete the supplied log rows, append eight free forms
\[
 1+x,\ 1+y,\ 1,\ 1+x,\ 1+y,\ 1-x,\ 1-y,\ 1.
\]
Their rows in $B$ are $2e_1,2e_2,2e_3,-e_1,-e_2,0,0$ and a balancing row on the final constant. The first five cancel the pivot contributions in the two outputs. The balancing row makes the column sums of $B$ equal to $(1,1,2)$. The domain is exactly the open square.

Take $N$ proportional to $(I\mid-A)$ and take $Y$ proportional to $(I\mid B)$ before adding the same large multiple of $(\one^\top,1,1,2)$ to each row. Clear denominators separately in the two matrices. The added vector lies in $\ker C$ and makes both $Y$ and $Y+N$ positive. The free block of $Y$ is a positive multiple of the identity plus a positive multiple of the all-ones matrix, hence invertible. The first three appended rows distinguish the pivot columns from one another and from every free column. Each pivot form also occurs as a free form, so no column of $N$ vanishes.

\paragraph{Conservation.}
In the formal existence proof a proportional copy can be made with $A+R\rightleftarrows W+R$. Adding the $W$ balance to the $A$ balance removes the copy's net contribution. The proof introduces fresh intermediates and eliminates them one at a time. This gives the same transfer as in Section~\ref{conserve}. How do we know that two independent rates have not been assigned to the same arrow? For any final arrow $p\to B+I$, choose $I\ne R$. Give this arrow its own species $T$ and replace it by
\[
 p\to B+T,\qquad T+R\to I+R.
\]
The $T$ balance equates the two fluxes and determines its ratio uniquely. Adding this balance to the $I$ balance restores the old contribution. The first rate is the old rate and the second is free. Only these two arrows change $T$, with opposite signs. This rules out self-reactions and repeated arrows at a cost of one species per arrow.

\paragraph{Checking the shared products.}
For the smaller example of Section~6 we need to check the actual sharing pattern. Group the 421 arrows by placing the 152 forward gates first and the 23 triggers next. Keep the other 246 arrows in their original relative order. Reaction 323 is the fourth trigger, hence number 156 in this order (index 155 in Lean). Reversing the order of the two species within a complex leaves its column unchanged.

Each of the last 246 fluxes must equal the flux of its assigned gate or trigger. To see this, subtract the assigned flux in each case. The auxiliary balances form a triangular system in these differences with nonzero diagonal. Once the differences vanish, the logarithms of the auxiliary ratios are determined in creation order. The column sums within a group are zero for a gate and give the corresponding base column for a trigger. Checking the input exponents then recovers the base monomials. The same elimination works for infinitesimal variations, even at a singular equilibrium. Lean checks these identities and the distinctness of the arrows against the list used by \texttt{shared\_example}.

\clearpage
\section{Reproducibility and scope}
\small
The computational supplement uses Python 3.11.15, SymPy 1.14.0 and mpmath 1.3.0 with assertions enabled. In the base matrices each column represents one reaction. In the enlarged list each reaction gives two inputs followed by two outputs. Reaction numbers in the supplement start at one. The checks reconstruct all product exponents and path sums and compare the generated list with the stored one. The script \texttt{compare\_lean.py} takes \texttt{Challenge.lean} as its argument. It checks both integer matrices and matches every reaction in the larger list using the permutation in Appendix~\ref{formal}.

For each prime $p$ in the rational ratios $q/\kappa$, solve $Y^\top b_p=\operatorname{ord}_p(q/\kappa)$. Then $z_i=\prod_p p^{(b_p)_i}$ gives an exact witness. The script propagates these powers through products and transports. Grouping fluxes by the fractional parts of their prime exponents leaves a rational stoichiometric sum in each group, checked to vanish. Normalization to total 267 scales all fluxes by the same square. Table~\ref{states} rounds these solutions. The plots use numerical evaluation. The interpolation tests for $k=3,4,5,8$ illustrate the arithmetic cost.

The formalization uses Lean 4.35.0 and Mathlib 4.35.0. Appendix~\ref{formal} identifies the checked statements. The explicit step, coefficient bit lengths and binary graph bound in Appendix~\ref{size} are conventional estimates. The numerical evaluations and figures are separate from the formal proofs.

\paragraph{Provenance.}
The author directed the research and the selection of results. The principal AI tools were Gemini Neon and GPT Astra 6.3. AI assistance contributed to the construction, verification, computation and exposition. GPT-6 in Codex developed the Lean 4.35 proofs and helped prepare the manuscript and formal statements. The verification included the first and last contact argument and an independent interpolation check of the sign polynomials.

\noindent\href{https://github.com/lixiviant-ai/palomar-nondegeneracy-gap/tree/4a713a7de846680c95ba96a61915c73e98c7ecf6}{Lean proofs and verification instructions on GitHub}.

\end{document}